\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Minimax estimation of weighted means with missing strata},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Minimax estimation with missing strata]{Minimax estimation of weighted means with missing strata}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
For independent observations in the unit interval, we classify when affine estimation of a positively weighted mean is minimax under squared loss. With no missing mass this holds for equal weights or at most three observations. With any positive unobserved mass it holds only up to two observations, even for equal observed weights. We give the optimal affine coefficients and a strict cubic improvement in every remaining case. The results include repeated sampling within strata.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & Unobserved mass destroys affine optimality from three observations & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & Independent bounded observations and repeated strata & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:A]{Theorem A} & Unique optimal affine rule from one scalar equation & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & Cubic improvement from four observations, with the converse in Proposition~\ref{prop:small} & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
The familiar binomial shrinkage rule mixes the sample proportion with one half. What happens when observations represent different population masses and their success probabilities are unrelated? We use the Bayes lower bound for minimax risk \cite{h}. Even a single unobserved stratum changes which polynomial degrees suffice.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\fill[sea!7] (0,0) rectangle (3,3);
\draw[ash] (0,0) rectangle (3,3);
\draw[cool] (0,.6)--(3,2.4);
\foreach \x in {.55,1.5,2.45} \node[pt] at (\x,{.6+.6*\x}){};
\node[above] at(1.5,3){worst means $tu$};
\draw[flow](3.4,1.5)--(4.6,1.5);
\begin{scope}[shift={(7.6,1.45)}]
\draw[->](-2.4,0)--(2.45,0) node[right]{$t$};
\draw[->](0,-1.1)--(0,1.65);
\draw[cool,domain=-2:2,samples=50] plot (\x,{.32*\x*\x});
\draw[hot,domain=-2:2,samples=50] plot (\x,{1-.32*\x*\x});
\draw[dashed,thick](-2.2,1)--(2.2,1);
\node[above right] at (.07,1){$1$};
\node[below] at (1.32,-.28){$1-t^2$};
\node[above] at (-1.65,.96){$t^2$};
\end{scope}
\end{tikzpicture}
\caption{A two-coordinate projection of the worst line. On it, a singleton moment gives $1-t^2$ and a difference of normalized triple moments gives $t^2$. The two corrections add to a constant risk derivative.}\label{fig:key}
\end{figure}
\endgroup
\section{The optimal affine rule}
Use signs $X_i\in\{-1,1\}$, independent with means $x_i\in[-1,1]$. Estimate $p^Tx$ for given $p_i>0$, $1\le i\le n$. Transform back to success probabilities by adding $\sum p_i$ to the sign estimate and dividing by two. The risk then divides by four.

For $T>0$ let $u_i\in(0,1)$ solve
\[
 p_i=T\frac{u_i}{(1-u_i^2)^2}.
\]
Choose $T$ so that $\sum_i b_i^2=1$, where $b_i=u_i^2/(1-u_i^2)$. This determines $T$ uniquely since the sum decreases continuously from infinity to zero. Put $a_i=T u_i/(1-u_i^2)$.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
The unique minimax affine estimate is $D=\sum_i a_iX_i$. Its maximum risk is $\sum_i a_i^2$. Equality holds precisely on the part of the line $x=tu$ in the parameter cube.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
Set $d=p-a$. The identities
\[
 d_i=a_i^2 u_i/T,\quad a_i u_i=T b_i,\quad d^Tu=T
\]
give
\[
 R_D(x)=\sum_i a_i^2+(d^Tx)^2-\sum_i a_i^2 x_i^2
        \le \sum_i a_i^2
\]
by Cauchy with unit vector $b$, with equality precisely on the stated line.

Give $u,-u$ equal prior masses. The risk averaged over these two points for the affine rule $c+v^T X$ is
\[
 c^2+\sum_i v_i^2(1-u_i^2)+((p-v)^Tu)^2.
\]
It is strictly convex, and the equations $a_i(1-u_i^2)=T u_i$ make $(0,a)$ its minimizer. Both points are worst for $D$.
\end{proof}

\section{Breaking the equalizer}
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
Suppose $n\ge4$. The affine optimum is unrestricted minimax if and only if all weights are equal. Otherwise a polynomial of degree at most three strictly improves its maximum risk.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
Write $M_S=\prod_{i\in S}X_i/u_i$ and $B_S=\sum_{i\in S}b_i$. At $x=tu$ independence and $X_i^2=1$ yield, for $s=|S|>0$,
\[
 \E_x[(D-p^Tx)M_S]/T
 = (s+B_S)t^{s-1}-(1+B_S)t^{s+1}.
\]
Indeed an index inside $S$ contributes $a_i/u_i=T(1+b_i)$ to the first coefficient. The outside sum minus the target contributes $-T(1+B_S)$ to the second.

For unequal weights there are triples $I,J$ with $B_I\ne B_J$, by adjoining two common indices to two unequal ones. Set
\[
 H=\frac{M_{\{1\}}}{1+b_1}
   +\frac12\left(M_I-(1+B_I)\frac{M_I-M_J}{B_I-B_J}\right).
\]
The residual moment of $H$ divided by $T$ is $(1-t^2)+t^2=1$ everywhere on the worst line. Thus $D-\epsilon H$ improves the risk uniformly on a neighbourhood of that line for small positive $\epsilon$, since the residual moment exceeds $T/2$ there and $H$ is bounded. On the compact complement the old risk has strict slack, and the perturbation converges uniformly to zero.

For common weight $p_0$, $b_i=1/\sqrt n$ and $a_i=p_0\sqrt n/(1+\sqrt n)$. Restrict to a common success probability with $\operatorname{Beta}(\sqrt n/2,\sqrt n/2)$ prior. The posterior mean of the target after $j$ successes is $np_0(2j-n)/(n+\sqrt n)$ by integration of the beta density. This is $D$, and the prior is supported on its worst line. Its Bayes risk matches the upper bound.
\end{proof}

For instance $p=(2,1,1,1)/5$ permits $I=\{1,2,3\}$ and $J=\{2,3,4\}$. The correction uses only known weights. The step size can also be made explicit.\begin{corollary}\label{cor:step}
With $H$ as above let $K=\max|H|$ on the sign cube, $a_*= \min_i a_i$ and $C=K[\sum_i p_i+n\sum_i(a_i+p_i)]$. Then with
\[
 \epsilon=T/(K^2+4C^2/a_*^2)
\]
the maximal risk decreases by at least $\epsilon T$.
\end{corollary}
\begin{proof}\phantomsection\label{pf:cor:step}
Write $\delta$ for the distance of $(a_i x_i)_i$ to the span of $b$. The risk slack in Theorem A is $\delta^2$. The closest line point in weighted Euclidean distance has each coordinate within $\delta/a_*$ of $x$. If its parameter lies outside the allowed interval, clipping the parameter back to the cube changes every coordinate by at most another $\delta/a_*$, by considering a largest $u_i$.

The residual moment $\E_x[(D-p^Tx)H]$ is $C$-Lipschitz in the maximum norm. Indeed common uniforms give probability of any sign mismatch at most $n/2$ times that distance. The change of target costs at most $K\sum p_i$ times the distance. Thus the new risk minus the old maximum is at most
\[
 -\delta^2-2\epsilon T+4\epsilon C\delta/a_*+\epsilon^2 K^2\le-\epsilon T
\]
by completing the square.
\end{proof}

\begin{proposition}\label{prop:small}
For $1\le n\le3$ the affine optimum is minimax among all estimates, for every choice of positive weights.
\end{proposition}
\begin{proof}\phantomsection\label{pf:prop:small}
Write $B=\sum_i b_i$ and $c=(3+B)/(1+B)$. Choose $t=0$ with probability $1-1/c$ and $t=\pm\sqrt c$ with equal remaining probabilities. This gives a prior on the worst line since $2b_i\le 1+B$ implies $cu_i^2\le1$. Its second and fourth moments are one and $c$.

The residual $D-p^Tx$ is orthogonal under the joint prior to every function of the data. Indeed the products $M_S$ span all functions on the sign cube. The empty and even cases vanish by symmetry. For singletons the residual moment formula uses $\E t^2=1$, and for a triple it uses $B_S=B$ and $\E t^4=c$. Thus $D$ is a posterior mean with constant risk on the prior support.
\end{proof}

\section{An unobserved part of the population}
Add $Lz$ to the sign target with $L>0$ known and $z\in[-1,1]$ unobserved. Several unsampled strata reduce to this model by taking their normalized weighted mean. For signs write
\[
 p_i=T u_i/(1-u_i^2)^2,\qquad
 a_i=T u_i/(1-u_i^2),\qquad b_i=u_i^2/(1-u_i^2).
\]
This time choose the unique $T>L$ solving
\[
 L/T+\sum_i b_i^2=1 .
\]
The left side decreases continuously from a value above one at $T=L$ to zero at infinity. The additional term has a geometric effect. It cuts the old worst line down to its two endpoints in the enlarged parameter space.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
The unique minimax affine rule is $D=\sum a_i X_i$, of risk at most $\sum a_i^2+LT$. It is unrestricted minimax for $n\le2$. For $n\ge3$ any three distinct coordinates give a cubic correction of strictly smaller maximum risk, including when the observed weights coincide.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
Let $d=p-a$. As before $d_i=a_i b_i$, but now $d^T u=T-L$. The risk is
\[
 \sum_i a_i^2-\sum_i a_i^2 x_i^2+(d^T x+Lz)^2 .
\]
Apply Cauchy to the unit vector $(b,\sqrt{L/T})$ and the vector $((a_i x_i)_i,\sqrt{LT}z)$. Equality in the risk bound requires $|z|=1$ and $x=zu$. The two points with these coordinates and equal prior masses give a strictly convex affine objective with unique minimum at $D$, since $a_i(1-u_i^2)=T u_i$. This proves the affine assertion.

For $M_S$ from Theorem B, at either worst point and for odd $s=|S|$,
\[
 \E[(D-p^Tx-Lz)M_S]
 =\sum_{i\in S}a_i(1/u_i-u_i)-T=(s-1)T .
\]
Even products have zero residual moment after averaging over the two points. Thus when $n\le2$ the posterior mean is $D$. For larger $n$, any triple gives residual moment $2T$ at both points. Subtracting a small positive multiple of its product improves the worst risk by compactness, as in Theorem B.
\end{proof}

There is a constructive step here as well. For a triple $S$ put $K=\prod_{i\in S}u_i^{-1}$, $C=K[\sum p_i+L+n(\sum(a_i+p_i)+L)]$ and
\[
 J=3\max\{1/\min_i a_i,1/\sqrt{LT}\},\qquad
 e=2T/(K^2+C^2J^2).
\]
Then $D-eM_S$ improves the maximum risk by at least $2Te$. Indeed, write $r$ for the distance of the second vector in the Cauchy argument to the first vector's span. The risk slack is $\delta^2=r^2+LT(1-z^2)$. Orthogonal projection onto that span gives a parameter $t$ with $|x_i-tu_i|\le r/a_i$ and $|t-z|\le r/\sqrt{LT}$.

The residual moment of $M_S$ as a function of $(x,z)$ has Lipschitz constant $C$ for the maximum norm by the common uniform coupling.  For $s=\operatorname{sign}(z)$, choosing either sign at zero,
\[
 |x_i-su_i|\le r/a_i +u_i |t-z| +u_i(1-|z|).
\]
Thus the maximum distance is at most $J\delta$, using $1-|z|\le\sqrt{1-z^2}$. The excess risk is at most $-\delta^2-4eT+2eCJ\delta+(eK)^2\le-2Te$.
\section{An endpoint reduction}
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
The classifications and risk bounds above hold for independent $[-1,1]$-valued observations with unrestricted laws of given means. For every degree bound, the minimax risk over polynomial estimates equals that for signs in the corresponding model. The classification of when the affine value is unrestricted minimax remains valid with repeated independent observations per stratum and equal weights within each stratum, counting individual observations.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
Sign laws give the lower bound. Given bounded observations $Y_i$, independently round $Y_i$ to a sign of conditional mean $Y_i$. The signs are independent with the required means. Replace any rule on the sign cube by its conditional expectation under this rounding. Jensen gives the upper bound and the resulting polynomial is the multilinear extension, preserving any degree bound by reduction modulo $X_i^2=1$.

With repeated strata, split each observed stratum weight equally among its observations. All upper bounds remain valid on restriction. The least favourable priors used for the affine lower bound and for unrestricted equality have equal means at equal weights, so they already belong to this restriction. The strict improvements remain strict by the same affine lower bound. This also works for identically distributed sampling within each stratum.
\end{proof}

For example, three equally weighted observations from one sampled stratum admit an affine minimax rule if that stratum exhausts the population. With any positive mass in an unobserved stratum, the product of the three signs improves the best affine rule. The change is qualitative even as the missing mass tends to zero.
\Needspace{6\baselineskip}\section{Questions}
For positive missing mass, what is the least polynomial degree achieving unrestricted minimax risk for $n$ observations from one sampled stratum? With no missing mass, what is the maximal relative loss of affine estimation over positive weight vectors of arbitrary length?
\section*{A boundary condition for missing mass}
In the sign experiment write $R(p,L)$ for the unrestricted minimax
squared risk, $V=\sum_i p_i^2$ and $h=(\sum_i p_i^4)^{1/4}$.
The worst line in Theorem~\ref{thm:A} suggests the local model
$x_i=t p_i/h$. For a correction $h b(\sum_i p_i^3 X_i/h^3)$ to
$p^TX$, the formal risk on this line, after subtracting $V$ and
dividing by $h^2$, is
\[
 2b'(t)+(|b(t)|+\lambda)^2-t^2,\qquad L=\lambda h.
\]
On the positive half-line the substitution $b=\lambda+2u'/u$
suggests a boundary term at the point where the worst missing sign
switches. The cubic improvement in Theorem~\ref{thm:C} leaves room
for a nonlinear limiting rule.

\begin{slateconjecture}
For every triangular array with $\max_i p_i/h\to0$ and $L/h\to
\lambda\in[0,\infty)$,
\[
 R(p,L)=V-h^2 e(\lambda)+o(h^2),
 \qquad
 e(\lambda)=\inf_{\int_0^\infty u^2=1}
 \left\{\int_0^\infty(4|u'|^2+t^2u^2)\,dt-2\lambda u(0)^2\right\}.
\]
The infimum is over real $H^1(0,\infty)$ functions with $tu\in L^2$.
\end{slateconjecture}

\begin{slatequestion}
Suppose $p_j/h\to c_j>0$ for $j\le r$, $\sum_{j\le r}c_j^4<1$,
and $\max_{i>r}p_i/h\to0$. At the same missing mass scale, is the
limit of $(V-R)/h^2$ determined by $(c_1,\ldots,c_r,\lambda)$ alone?
What variational problem couples the $2^r$ observed sign patterns
to the half-line problem?
\end{slatequestion}

\begin{slatequestion}
Take $d$ independent diffuse arrays as above with common $h$,
estimate their vector of targets under squared Euclidean loss and
allow an unobserved displacement in $hK$ for a fixed centrally
symmetric convex body $K\subset\R^d$. After subtracting $\sum_j V_j$
and dividing by $h^2$, does the minimax risk converge to
\[
 \inf_b\sup_{t\in\R^d}\left\{
 2\operatorname{div} b(t)+\max_{z\in K}\|b(t)-z\|^2-\|t\|^2
 \right\},
\]
where $b$ ranges over continuously differentiable vector fields of
at most linear growth?
\end{slatequestion}

\end{document}